\documentclass[11pt]{article}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{booktabs}
\usepackage[hidelinks]{hyperref}

\newtheorem{theorem}{Theorem}

\title{A Vacuous Soundness Theorem, Caught and Pinned:\\
Refuting an Uninhabited Groth16 Knowledge-Soundness\\
Assumption in Lean 4}
\author{Ryan Williams\\
Sovereign Mohawk Proto LLC, Seattle, Washington, USA\\
ORCID: 0009-0005-1126-7004\\
Email: \texttt{r.williamspbg@gmail.com}\\
GitHub: \texttt{rwilliamspbg-ops}}
\date{1 January 2027}

\begin{document}
\maketitle

\begin{abstract}
Formalization projects often carry cryptographic hardness properties as
explicit hypotheses when the ambient library cannot prove them. This note
documents a case where that practice concealed a worse defect: the hypothesis
was not merely unproved but uninhabited, so the theorem consuming it held
vacuously. In a Lean~4 refinement model of a Groth16 weight-update verifier for
federated learning, the predicate \texttt{weightImplVerify} formalizes only the
debinding half of verification --- equality of two derived hashes, equality of
the verification-key binding, and a non-zero dataset commitment --- while the
deployed verifier additionally runs the pairing check over the compiled R1CS.
The statement $\mathrm{weightImplVerify}\ \mathit{stmt}\ p = \mathrm{true}
\rightarrow \exists w,\ \mathrm{WeightRelation}\ \mathit{stmt}\ w$, packaged as
a structure \texttt{Groth16KnowledgeSound}, is therefore false about this
predicate: we exhibit an accepted statement with
$\mathrm{grad\_norm\_bound} = 2^{63}$ for which no witness satisfies the
relation, prove $\neg\mathrm{Groth16KnowledgeSound}$, and characterize the
structure as equivalent to ``acceptance implies honest derivation.'' The
vacuous theorem was removed, the refutation is retained as a machine-checked
regression pin, and the surviving refinement is restated on the honest locus,
proved equal to the satisfiability locus of the relation. An independent
scoped review found the defect; its four findings were closed in subsequent
pull requests, and the remediated tree has not been re-reviewed. We claim no
Groth16 knowledge soundness, no trusted-setup security, and no security of the
deployed verifier.
\end{abstract}


\medskip
\noindent\textbf{Artifacts.} Lean sources are included in the \texttt{anc/}
directory of the submission archive and are available in the public repository
at commit \texttt{f82edc86a26ccbbb77a1bfb029ad7ea514854934} \cite{smp-repo}.

\section{Introduction: the vacuity hazard}

A common pattern in applied formalization is to state the hard cryptographic
fact one cannot yet prove --- a hardness assumption, a soundness property, a
group law --- as an explicit hypothesis or structure, prove everything else
from it, and record the assumption in a claim boundary. Done carefully, this
is honest engineering: the boundary between proved and assumed is visible.

This note is about how that pattern fails. The failure is not that the
assumption is unproved. It is that the assumption, as formalized, is
\emph{uninhabited}: no object satisfies it, because the predicate it quantifies
over does not mean what its name suggests. Every theorem consuming the
assumption then holds vacuously --- true, kernel-checked, and worthless as
evidence about the system. Worse, the vacuity is invisible to the usual checks:
there is no \texttt{sorry}, no extra axiom, and the statement reads exactly
like the intended security property.

The setting is a Lean~4 refinement model of a Groth16 \cite{groth16}
weight-update verifier for federated learning \cite{mcmahan,blanchard}: a
prover claims a model-weight update was derived honestly from a committed
dataset within a gradient-norm bound, and a verifier checks a proof. The
formalized acceptance predicate captured only part of the deployed verifier.
An assumption named \texttt{Groth16KnowledgeSound} then asserted, in effect,
that acceptance by that partial predicate implies the existence of a witness
satisfying the full relation. That is false, and --- the point of this note ---
provably false inside the same formalization, by exhibiting one accepted
statement with no witness.

The repair is as instructive as the defect. Rather than deleting the episode,
the development now retains the refutation as a machine-checked regression pin,
characterizes exactly what the false assumption was equivalent to, and restates
the surviving refinement on the locus where it is true. We also record the
audit history, including the limits of that review, because the provenance of
a negative result is part of its value.

We claim no Groth16 knowledge soundness, no trusted-setup security, and no
security of the deployed verifier. Mechanized Groth16 soundness for a deployed
verifier exists in the literature \cite{bailey-miller}; it was not adopted here
(Mathlib version pin) and proves a different statement about a different
verifier.

\section{The model: two verifiers, one predicate}

The deployed verifier does two things: (i) \emph{debinding} checks --- that
hashes derived from the statement and proof agree, that the verification-key
binding matches the pinned key, and that the dataset commitment is non-zero;
and (ii) the Groth16 pairing check over the compiled R1CS circuit, which is
where knowledge soundness would actually come from.

The Lean predicate \texttt{weightImplVerify} formalizes only (i). Its exact
acceptance behavior is characterized in the development
(\texttt{weight\_impl\_accept\_iff}), together with completeness on honest
statements (\texttt{weight\_impl\_complete}), the binding property
(\texttt{weight\_impl\_binding}), and negative controls rejecting a zero
dataset commitment and a wrong hash
(\texttt{weight\_impl\_rejects\_zero\_dataset},
\texttt{weight\_impl\_rejects\_wrong\_hash}). The relation a witness must
satisfy, \texttt{WeightRelation}, is defined in
\texttt{Theorem5Cryptography.lean}; among other constraints it bounds the
gradient norm and the number of training steps (the latter below $2^{32}$, a
prover-side bound stronger than the R1CS in that respect).

\begin{center}
\begin{tabular}{lll}
\toprule
 & Deployed verifier & \texttt{weightImplVerify} (Lean)\\
\midrule
Hash debinding & yes & yes\\
VK binding equality & yes & yes\\
Non-zero dataset commitment & yes & yes\\
Pairing check over R1CS & yes & \textbf{no}\\
\bottomrule
\end{tabular}
\end{center}

The gap in the last row is the whole story. Acceptance by
\texttt{weightImplVerify} says the statement is well-bound to its keys and
commitments. It says nothing about whether a witness exists, because the check
that would enforce witness existence is precisely the one not modeled.

\section{The uninhabited assumption}

The assumption structure \texttt{Groth16KnowledgeSound} packaged the statement
\[
\forall\ \mathit{stmt}\ p,\quad
\mathrm{weightImplVerify}\ \mathit{stmt}\ p = \mathrm{true}
\;\rightarrow\; \exists w,\ \mathrm{WeightRelation}\ \mathit{stmt}\ w .
\]
Read quickly, this is ``the verifier is knowledge-sound.'' Read against the
definition of \texttt{weightImplVerify}, it asserts that debinding alone
implies satisfiability. The development now proves the negation, in three
steps (all in \texttt{proofs/Refinement/ZKCircuit.lean}, namespace
\texttt{Refinement}).

\begin{theorem}[Negative control]
\texttt{weight\_impl\_accepts\_without\_relation}:
\[
\exists\ (\mathit{stmt} : \mathrm{WeightStatement})\
(p : \mathrm{WeightProof}),\quad
\mathrm{weightImplVerify}\ \mathit{stmt}\ p = \mathrm{true}
\;\wedge\; \neg\,\exists w,\ \mathrm{WeightRelation}\ \mathit{stmt}\ w .
\]
The witness statement has $\mathrm{grad\_norm\_bound} = 2^{63}$, outside the
range the relation admits, while satisfying every debinding check.
\end{theorem}

\begin{theorem}[Refutation]
\texttt{groth16KnowledgeSound\_uninhabited}:
$\neg\mathrm{Groth16KnowledgeSound}$.
\end{theorem}

\begin{theorem}[Characterization]
\texttt{groth16KnowledgeSound\_iff\_acceptance\_implies\_honest}:
\[
\mathrm{Groth16KnowledgeSound} \iff
\forall\ \mathit{stmt}\ p,\ 
\mathrm{weightImplVerify}\ \mathit{stmt}\ p = \mathrm{true}
\rightarrow \mathrm{WeightHonestStatement}\ \mathit{stmt},
\]
where \texttt{WeightHonestStatement} is the honest-derivation predicate. In
words: the ``soundness assumption'' was equivalent to assuming that everything
the debinding predicate accepts was honestly derived --- it assumed the
conclusion.
\end{theorem}

The characterization is the part worth generalizing. An uninhabited hypothesis
is rarely uninhabited by accident; it is usually equivalent to some plainly
circular statement, and proving the equivalence converts a subtle modeling
error into an obvious one that reviewers and future maintainers cannot
reintroduce unknowingly. The refutation and characterization are retained in
the source as regression pins: if a future change reintroduces the assumption
in this form, the build breaks.

\section{What survives: the honest locus}

Removing the vacuous theorem does not remove everything. Define the honest
locus by \texttt{WeightHonestStatement}. The development proves
\begin{theorem}
\texttt{weight\_honest\_statement\_iff\_relation}:
$\mathrm{WeightHonestStatement}\ \mathit{stmt} \iff
\exists w,\ \mathrm{WeightRelation}\ \mathit{stmt}\ w$.
\end{theorem}
So the honest locus is exactly the satisfiability locus of the relation, and
the refinement results --- acceptance characterization, completeness, binding,
negative controls --- are restated there, where they are true and
non-vacuous.

One composition theorem requires an explicit caveat.
\texttt{weight\_impl\_external\_soundness\_composition} (with its consistency
companion \texttt{weight\_impl\_external\_soundness\_composition\_consistent})
is cited in the development only as a consistency/non-vacuity witness: its
conclusion already follows from the honest-locus hypothesis alone, as the
external reviewer pointed out. It is not an extraction result and not a
soundness result, and this note does not present it as one. Recording that
redundancy, rather than quietly deleting or quietly keeping the theorem, is
part of the claim hygiene this note advocates.

\section{Audit history}

The defect (finding F1) was found by an independent scoped review by Junhao
Chen (SIGS, Tsinghua University) on 28 December 2026, covering the claim
boundary and the ZK refinement; the review passed the development with four
findings F1--F4. F1 was the vacuous \texttt{Groth16KnowledgeSound}; the
remaining findings concerned relation gaps, claim drift, and CI
reproducibility. The reviewer verified F1 closed; F1--F4 were fixed in pull
requests \#797--\#800 merged 29 December 2026, and
\texttt{Groth16KnowledgeSound} is delisted from the standing assumptions and
carried by no theorem.

The limits of that review are part of the record. It was a scoped review, not
a certification and not a whole-system audit. The reviewer did not run
\texttt{lake build} or \texttt{\#print axioms} locally. The remediated tree has
not been re-reviewed. The audit sign-off documents are included in
\texttt{anc/} so readers can see exactly what was and was not checked. The
reviewer is credited as reviewer, not co-author.

\section{Proof status and standing assumptions}

There is no \texttt{sorry}, \texttt{admit}, or declared axiom in
\texttt{proofs/} (grep-verified 1 January 2027), and no
\texttt{native\_decide} in \texttt{ZKCircuit.lean} or
\texttt{Theorem5Cryptography.lean}. Repo-wide, 11 declarations elsewhere carry
\texttt{Lean.ofReduceBool} via \texttt{native\_decide} (negative controls and
an IEEE testbed), disclosed in \texttt{CLAIM\_BOUNDARY\_V1.md} Section~4; none
is cited here. The repository carries four standing assumptions elsewhere in
the development (including an undischarged float-order hypothesis, a primality
fact, a Schnorr discrete-log hardness hypothesis, and Ed25519 group laws whose
unrestricted form was itself refuted and is vacuous in that form); none is
consumed by the theorems cited here. Compilation evidence is the repository CI
(formal-proof verification workflows) at commit
\texttt{f82edc86a26ccbbb77a1bfb029ad7ea514854934}, with zero open pull requests
at the 1 January 2027 check; this packet's review was plain-text and did not
independently re-run compilation.

\section{Claim boundary and limitations}

\begin{itemize}
\item No Groth16 or $q$-SDH knowledge soundness is proved. There is no real
trusted setup in scope (single-party development setup; production paths fail
closed).
\item The verification-key binding check is debinding/identity, not soundness.
Ed25519 attestation elsewhere in the system is not a zero-knowledge proof.
\item The MiMC hash in the model is a surrogate fold with parameterized round
constants. Model-to-Go correspondence is empirical (pinned vectors), not
machine-checked refinement of the deployed binary.
\item \texttt{WeightRelation}'s training-step bound ($<2^{32}$) is a
prover-side bound, stronger than the R1CS in that respect; statements about
the relation inherit that strengthening.
\item Bailey--Miller's formal-snarks-project mechanizes Groth16 AGM soundness
for a deployed verifier \cite{bailey-miller}; it was not adopted (Mathlib
version pin) and is a different statement. Nothing here should be read as
transferring that result to this system.
\item The general lesson is scoped: explicit-hypothesis formalization is not
condemned. The claim is that inhabitation of such hypotheses must itself be
checked --- by a negative control, a model, or an equivalence characterization
--- before theorems consuming them are quoted as evidence.
\end{itemize}

\section{Methodology and AI provenance}

Theorem statements were checked against the Lean~4 sources at commit
\texttt{f82edc86a26ccbbb77a1bfb029ad7ea514854934} of the public repository
\cite{smp-repo}, toolchain \texttt{leanprover/lean4:v4.30.0-rc2}, with Mathlib
\cite{lean4,mathlib}. The \texttt{anc/} directory contains
\texttt{ZKCircuit.lean}, \texttt{Theorem5Cryptography.lean},
\texttt{lean-toolchain}, \texttt{lakefile.lean} (the repository's Lake file is
a \texttt{.lean} file, included as-is), \texttt{lake-manifest.json},
\texttt{CLAIM\_BOUNDARY\_V1.md}, and the two 28 December 2026 audit sign-off
documents. Ancillary files are published unchecked by the archive; a full
repository checkout is needed to build.

This work was developed by the author with AI assistance (Muse) for code
review, claim checking, and manuscript preparation. All theorem statements
were checked against the Lean~4 sources at the cited commit; the author
understands the statements, proofs, and limitations claimed and takes
responsibility for the submission. The external scoped review by Junhao Chen is
credited as review, not co-authorship. All submission attestations are the
author's personally.

\section{Conclusion}

A soundness assumption that quantifies over a partial predicate can be not
merely unproved but false, and every theorem downstream of it vacuous, while
all surface checks pass. The antidote demonstrated here is mechanical: exhibit
an accepted-but-unsatisfiable instance, prove the assumption uninhabited,
characterize what it was equivalent to, restate what survives on the locus
where it is true, and pin the refutation in the source so it cannot regress.
Formalization projects that carry cryptographic hypotheses explicitly ---
including this one --- should treat inhabitation checks as part of the claim
boundary, not as optional hygiene.

\end{document}